\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{booktabs}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Exceptional times of critical dynamical percolation on the square lattice},pdfauthor={Yan Ru Pei},pdfkeywords={dynamical percolation, exceptional times, bond percolation, square lattice, arm exponents, Hausdorff dimension}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Hh}{\mathbb H}
\newcommand{\1}{\mathbf 1}
\newcommand{\La}{\Lambda}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries Exceptional times of critical dynamical percolation\\ on the square lattice}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25577439}}
\begin{document}
\maketitle
\begin{abstract}
In dynamical percolation on the square lattice every edge is resampled at rate one, independently of the others. At the critical density \(1/2\) there is almost surely no infinite open cluster at a given time, but Garban, Pete and Schramm proved that there are random exceptional times at which one exists. We show that the set of these times has Hausdorff dimension \(31/36\). The times at which an infinite open cluster and an infinite dual cluster coexist have dimension \(2/3\), and for dynamical percolation in a half-plane the exceptional times have dimension \(5/9\). These are the values known for site percolation on the triangular lattice. On the square lattice Tassion and Vanneuville had proved the lower bounds \(3/4\) and \(1/2\) for the first two. The methods are those of Schramm and Steif, of Garban, Pete and Schramm, and of Tassion and Vanneuville. The new input is a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. We take its results as given: the exponents for one arm and for even numbers of alternating arms in critical bond percolation on the square lattice, and Cardy's formula. We also find the expected number of pivotal edges of the three arm events up to factors \(R^{o(1)}\).
\end{abstract}

\section{Introduction}

\subsection{Results}

In dynamical percolation, introduced by H\"aggstr\"om, Peres and Steif \cite{HPS}, the edges of a graph are open or closed and each edge is resampled at rate \(1\), independently of the others. We consider the square lattice \(\Z^2\) at \(p=\frac12\), the critical point of bond percolation \cite{Kesten}, with the stationary law. At a resampling the edge becomes open with probability \(\frac12\), so an edge changes its state at rate \(\frac12\). We write \(\omega_t\), \(t\ge0\), for the configuration at time \(t\).

For each fixed \(t\) there is almost surely no infinite open cluster in \(\omega_t\). By Fubini's theorem the set of times with an infinite open cluster almost surely has Lebesgue measure \(0\), but it need not be empty. Garban, Pete and Schramm \cite{GPS} proved that on \(\Z^2\) it is almost surely not empty. We determine its dimension.

An edge \(e^*\) of the dual lattice \(\Z^2+(\frac12,\frac12)\) is called open if the edge \(e\) which it crosses is closed. At \(p=\frac12\) the dual configuration has the same law as the original one. We also consider the half-plane \(\Hh=\Z\times\Z_{\ge0}\) with its nearest-neighbour edges.

\begin{theorem}\label{th:main}
Consider critical dynamical bond percolation. The following holds almost surely.
\begin{enumerate}
\item[(i)] The set of times at which there is an infinite open cluster in \(\Z^2\) has Hausdorff dimension \(\frac{31}{36}\).
\item[(ii)] The set of times at which there are both an infinite open cluster and an infinite dual-open cluster in \(\Z^2\) has Hausdorff dimension \(\frac23\).
\item[(iii)] For dynamical percolation in the half-plane \(\Hh\), the set of times at which there is an infinite open cluster has Hausdorff dimension \(\frac59\).
\end{enumerate}
\end{theorem}

The proof uses results of the preprint \cite{OAI}, which has not been refereed: the arm exponents for bond percolation on \(\Z^2\) (its Corollary~1.3, display~(1.6)) for all three parts, and Cardy's formula (its Theorem~1.2) for part (iii). We take these two statements as given. An AI-assisted check of the parts of \cite{OAI} on which they rest, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the two statements. The main ones are the proof of Lemma~14.1 there, where the printed references form a circle which an estimate in the same proof removes, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point (called \(p\) there). After taking differences only finitely many positions remain, all far from this point, and the path from it to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed. Both statements that we use depend on it, and so do all results of the present paper. Our check does not replace peer review.

Everything else that we use from the literature holds on \(\Z^2\) and is published.

\paragraph{Change since version 2.} Only the account of the status of \cite{OAI} has changed. In the reply to the audit, a remark on the cost at the boundary point in (9.7) is removed, because it is not a separate reason, and a sentence on the further checks of the audit is added. The remark on Lemma~14.1 now says that its proof contains the estimate which removes the circle. Version 2 differed from version 1 only in the same account and in the abstract. The theorems and proofs are the same in all versions.

The upper bounds in Theorem~\ref{th:main} come with an estimate for the number of pivotal edges, which is sharp on the scale of exponents. An edge is pivotal for an event if changing its state changes whether the event occurs. For \(i=1,2,3\) let \(A_i(R)\) be the arm events to distance \(R\) which correspond to the three parts of the theorem; they are defined in Section~\ref{sec:inputs}. Put
\begin{equation}\label{eq:zetas}
 \zeta_1=\tfrac5{48},\qquad\zeta_2=\tfrac14,\qquad\zeta_3=\tfrac13 .
\end{equation}

\begin{proposition}\label{pr:influence}
For \(i=1,2,3\) the expected number of pivotal edges of \(A_i(R)\) is \(R^{3/4-\zeta_i+o(1)}\) as \(R\to\infty\).
\end{proposition}

For the one-arm event this is \(R^{31/48+o(1)}\). In all three cases the dimension is
\begin{equation}\label{eq:dim}
 d_i=\frac{3/4-\zeta_i}{3/4}=1-\tfrac43\zeta_i ,\qquad d_1=\tfrac{31}{36},\quad d_2=\tfrac23,\quad d_3=\tfrac59 .
\end{equation}

\subsection{Previous work}\label{sec:previous}

Schramm and Steif \cite{SS} proved that exceptional times exist for critical site percolation on the triangular lattice. They found the upper bounds in the triangular-lattice column of Table~\ref{tab:known} and, for one cluster in the plane, the lower bound \(1/6\). Their work uses the critical exponents of this model, which follow from Smirnov's theorem \cite{Smirnov} and the theory of SLE \cite{LSW,SW}. Garban, Pete and Schramm \cite{GPS} proved sharp decorrelation estimates by a study of the Fourier spectrum. They found the dimension \(31/36\) and, in the half-plane, \(5/9\) on the triangular lattice, and they proved existence and positive dimension on \(\Z^2\). Tassion and Vanneuville \cite{TV} gave a second proof by differential inequalities. Their estimates hold for all arm events, including events which are not monotone, and also on \(\Z^2\). They write the dimension as
\[
 \frac{2-\zeta_4-\zeta}{2-\zeta_4},
\]
where \(\zeta\) is the exponent of the arm event and \(\zeta_4\) that of the four-arm event, and they deduce lower bounds. On \(\Z^2\) these are the bounds in Table~\ref{tab:known}. They come from the estimates \(\pi_1(R)\ge cR^{-1/6}\), \(\pi_2(R)\ge cR^{-1/3}\) and \(\alpha_4(R)\ge cR^{-4/3}\) of \cite[Section~6.4]{DMT} for one, two and four arms, and for one cluster \cite{TV} note that \(3/4\) also follows from \cite{GPS} and these estimates. The estimates rest on the half-plane one-arm exponent \(\frac13\) for bond percolation on \(\Z^2\), which goes back to Ikhlef and Ponsaing \cite{IP}. The preprint \cite{Zhou} reports that one step in \cite{IP} needs a correction and gives a corrected proof, which we have not checked. So on \(\Z^2\) the other exponents were the main missing piece. With \(\zeta_4=\frac54\) the formula is \eqref{eq:dim}, and Theorem~\ref{th:main} is this formula with the exponents of \cite{OAI}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Times with & Triangular lattice & Square lattice, before\\
\midrule
an infinite open cluster & \(31/36\) \cite{SS,GPS} & at least \(3/4\) \cite{GPS,DMT,TV}\\
infinite open and dual clusters & \(2/3\) \cite{SS,TV} & at least \(1/2\) \cite{DMT,TV}\\
an infinite open cluster, half-plane & \(5/9\) \cite{SS,GPS} & none stated\\
\bottomrule
\end{tabular}
\caption{Hausdorff dimensions of sets of exceptional times. For the triangular lattice the upper bounds are due to \cite{SS}. For the half-plane of \(\Z^2\) we found no stated bound. The estimates quoted in the text and \cite[Theorem~1.4]{TV} give at least \(1/2\).}\label{tab:known}
\end{table}

What remains is to check that every step works on \(\Z^2\) with exponents that are only known up to factors \(R^{o(1)}\), and to write out the upper bounds. They need the number of pivotal edges, including those close to the boundary, for an event that is not monotone in part (ii) and in a region with a boundary in part (iii). The exponents enter only for arms that start at a fixed distance. No exponent for an annulus with two large radii is needed. Other preprints \cite{TYZ,ZhouSLE} claim convergence of the exploration path of bond percolation on \(\Z^2\) to SLE\(_6\) by different routes. We have not checked them and do not use them.

There are almost surely no times at which \(\Z^2\) contains two infinite open clusters. This is stated with a short sketch of proof at the end of Section~9 of \cite{GPS}, and it needs no exact exponent. On the triangular lattice \cite{TV} obtain a fourth value, dimension \(1/9\) for the times at which there are two disjoint infinite open paths from a neighbourhood of the origin and an infinite dual cluster. This involves three arms. The exponents in \cite{OAI} are for one arm and for even numbers of alternating arms, so we do not obtain this value on \(\Z^2\).

\section{Arm events and inputs}\label{sec:inputs}

\paragraph{Notation.} Distances are sup-distances. Let \(\La_R=[-R,R]^2\) and \(\La_R^+=[-R,R]\times[0,R]\). The law of critical percolation is \(\Prob\). Constants \(C,c>0\) may change from line to line, and \(o(1)\) refers to \(R\to\infty\) or \(t\to0\). We fix a large integer \(n_0\). Constants may depend on \(n_0\), exponents do not, and all statements hold for every sufficiently large \(n_0\). For \(R>n_0\) let
\begin{itemize}
\item \(A_1(R)\) be the event that there is an open path in \(\Z^2\) from \(\La_{n_0}\) to \(\partial\La_R\),
\item \(A_2(R)\) be the event that there are an open path and a dual-open path from \(\La_{n_0}\) to \(\partial\La_R\),
\item \(A_3(R)\) be the event that there is an open path in \(\Hh\) from \(\La_{n_0}^+\) to distance \(R\) from the origin.
\end{itemize}
A dual path starts at a dual vertex in \(\La_{n_0}\) and reaches \(\partial\La_R\) when it comes within distance \(\frac12\) of it. Let \(\pi_i(R)=\Prob(A_i(R))\), and \(\pi_i(R)=1\) for \(R\le n_0\).

For an edge \(e=xy\) with midpoint \(m\) let \(E_4(e,r)\) be the event that there are four arms from \(e\) to distance \(r\) from \(m\). These are two disjoint open paths, one from \(x\) and one from \(y\), which do not use \(e\), and two dual-open paths, one from each end of \(e^*\), which separate them. Let \(\alpha_4(r)=\Prob(E_4(e,r))\) for \(r\ge1\) and \(\alpha_4(r)=1\) for \(r<1\).

\paragraph{Exponents.} By \cite[(1.6)]{OAI},
\begin{equation}\label{eq:exponents}
 \pi_1(R)=R^{-\zeta_1+o(1)},\qquad \pi_2(R)=R^{-\zeta_2+o(1)},
\end{equation}
and for every \(\varepsilon>0\) there is \(C_\varepsilon\) such that
\begin{equation}\label{eq:four}
 C_\varepsilon^{-1}r^{-5/4-\varepsilon}\le\alpha_4(r)\le C_\varepsilon r^{-5/4+\varepsilon}\qquad(r\ge1).
\end{equation}
In \cite{OAI} the one-arm statement is for an open path from \(0\) to a large circle. By Harris' inequality replacing \(0\) by \(\La_{n_0}\) costs a constant factor. The statements for two and four arms are for arms from a disc of a fixed, sufficiently large radius to a large circle. We write \(r_2\) for this radius in the case of four arms. Discs and boxes are compared by inclusion. For the upper bound in \eqref{eq:four}, \(E_4(e,r)\) is contained in the event of four alternating arms from the disc of radius \(r_2\) around \(x\) to the circle of radius \(r-1\) around \(x\). For the lower bound, by localization \cite[Proposition~6.5]{DMT} the four arms from \(\partial\La_{r_2}\) may be required to start in four prescribed, separated intervals of \(\partial\La_{r_2}\), at the cost of a constant factor. For any such starting points some configuration of the finitely many edges inside \(\La_{r_2}\) joins them to the ends of \(e\) and \(e^*\). It has probability at least \(c(r_2)>0\) and is independent of the arms.

\paragraph{Quasi-multiplicativity.} For \(i=1,2,3\) and \(n_0\le r\), \(4r\le R\),
\begin{equation}\label{eq:qm}
 \pi_i(r)\,\pi_i(4r,R)\le C\pi_i(R),\qquad \pi_i(r/8)\le C\pi_i(r),
\end{equation}
where \(\pi_i(4r,R)\) is the probability of arms of the same type from distance \(4r\) to distance \(R\).
For \(i=1,3\) this follows from the Russo--Seymour--Welsh theorem and Harris' inequality. For \(i=2\) it is \cite[Proposition~A.1]{SS}, which includes \(\Z^2\).

\paragraph{Three arms in a half-plane.} For a boundary point of a half-plane let \(h(b,\rho)\) be the larger of the probabilities that there are three disjoint arms in the half-plane from distance \(b\) to distance \(\rho\) of this point, in the order dual, open, dual or in the order open, dual, open. Then
\begin{equation}\label{eq:three}
 h(b,\rho)\le C\,(b/\rho)^2\qquad(1\le b\le\rho).
\end{equation}
For the order open, dual, open this is \cite[(6.7)]{DMT} with cluster weight \(q=1\). A half-plane of \(\Z^2\) lies in the half-plane of the dual lattice whose boundary is \(\frac12\) further out. Duality at \(p=\frac12\) exchanges open and dual-open there and gives the other order, with the centre, \(b\) and \(\rho\) moved by at most \(1\).

\paragraph{Two times.} Let \(\ell(t)=\min\{r\in\N:r^2\alpha_4(r)\ge1/t\}\) for \(0<t\le1\).

\begin{lemma}[after \cite{TV}]\label{le:two}
For \(i=1,2,3\) there is \(C\) such that for all \(R>n_0\) and \(0<t\le1\)
\begin{equation}\label{eq:two}
 \Prob\bigl(\omega_0\in A_i(R),\ \omega_t\in A_i(R)\bigr)\le C\,\frac{\pi_i(R)^2}{\pi_i(\min(\ell(t),R))} .
\end{equation}
\end{lemma}

\begin{proof}
Theorem~1.4 of \cite{TV} says that, for radii \(\ell(t)\le r\le R\), the probability that an arm event from \(r\) to \(R\) occurs at both times is at most a constant times the square of its probability. It holds for bond percolation on \(\Z^2\) \cite[Section~10]{TV} and for all arm events in the plane and the half-plane, whether they are monotone or not. In \cite{TV} the parameter is the probability \(1-e^{-t}\) that an edge has been resampled, and the four arms start at a fixed distance. By \cite[(1)]{TV} both change \(\ell\) by a bounded factor. So there is a constant \(C_0\ge n_0\) such that the theorem applies for \(r\ge\ell':=C_0\ell(t)\).

If \(4\ell'>R\), then \(\pi_i(\min(\ell(t),R))\le C\pi_i(R)\) by \eqref{eq:qm}, and the left side of \eqref{eq:two} is at most \(\pi_i(R)\). If \(4\ell'\le R\), we use the arms up to distance \(\ell'\) at time \(0\) only, and the arms from \(4\ell'\) to \(R\) at both times. These events are independent, so by \eqref{eq:qm} the left side is at most
\[
 \pi_i(\ell')\cdot C\pi_i(4\ell',R)^2\le C\,\frac{\pi_i(R)^2}{\pi_i(\ell')}\le C\,\frac{\pi_i(R)^2}{\pi_i(\ell(t))} .
\]

Two remarks on the proof of \cite[Theorem~1.4]{TV} for our events. For one open arm in the plane, a pivotal edge at distance \(r\) from the origin has four arms to distance \(r/4\), so the proof of \cite[Lemma~5.3]{TV} applies as it stands; this case is also \cite[(9.2)]{GPS}. For one open arm in the half-plane, quasi-multiplicativity at two times follows from the Russo--Seymour--Welsh theorem and Harris' inequality. Indeed the pairs \((\omega_0(e),\omega_t(e))\) are independent for different \(e\), and the probability that \(e\) is open at time \(t\) given \(\omega_0(e)\) is increasing in \(\omega_0(e)\). So \((\omega_0,\omega_t)\) can be written as an increasing function of independent variables, and Harris' inequality applies to it. In particular an increasing event occurs at both times with probability at least the square of its probability. The same holds if the edges outside a given set are resampled with probability one, which is the form used in \cite[Lemmas~4.2 and~5.2]{TV}. According to \cite{TV} the two cases with one open arm also follow directly from \cite{GPS}.
\end{proof}

\paragraph{One arm in the half-plane.} The exponent \(\zeta_3\) is not stated in \cite{OAI}. For \(\Z^2\) it goes back to \cite{IP}, see Section~\ref{sec:previous}. We derive it from Cardy's formula \cite{Cardy}, as on the triangular lattice \cite{SW}.

\begin{lemma}\label{le:half}
\(\pi_3(R)=R^{-1/3+o(1)}\).
\end{lemma}

\begin{proof}
For \(M\ge2\) consider the half-annulus \(\{1<|z|<M,\ \operatorname{Im}z>0\}\). The logarithm maps it to a rectangle of length \(\log M\) and width \(\pi\). Mark the points \(a=-1\), \(b=1\), \(c=M\), \(d=-M\), so that the arcs from \(a\) to \(b\) and from \(c\) to \(d\) are the two semicircles. Their cross-ratio in \cite[Theorem~1.2]{OAI} is \((16+o(1))/M\) as \(M\to\infty\), and the crossing probability in Cardy's formula is of order \(x^{1/3}\) as the cross-ratio \(x\) tends to \(0\). So, as the mesh of the lattice tends to \(0\), the probability of an open crossing between the two semicircles tends to a number \(g(M)\) with \(cM^{-1/3}\le g(M)\le CM^{-1/3}\). The theorem allows us to take the lower side of the discrete domains on the boundary row of \(\Hh\), and it treats all boundary edges as random, as in \(\Hh\).

The half-annulus between \(\La_r^+\) and \(\La_{rM}^+\) contains the one with radii \(\sqrt2\,r\) and \(rM\) and is contained in the one with radii \(r\) and \(\sqrt2\,rM\). So there is \(r(M)\) such that its crossing probability is between \(cM^{-1/3}\) and \(CM^{-1/3}\) for \(r\ge r(M)\). By the Russo--Seymour--Welsh theorem and Harris' inequality, \(\pi_3\) is quasi-multiplicative with a constant that does not depend on \(M\). For \(K\) successive half-annuli of ratio \(M\) this gives
\[
 \bigl|\log\pi_3\bigl(r(M)M^K\bigr)+\tfrac K3\log M\bigr|\le CK+C(M).
\]
Divide by \(K\log M\) and let \(K\to\infty\), then \(M\to\infty\). Values of \(R\) between \(r(M)M^K\) and \(r(M)M^{K+1}\) are covered by monotonicity.
\end{proof}

\section{Pivotal edges}\label{sec:pivotal}

For an event \(B\) that depends on finitely many edges let \(I_e(B)\) be the probability that \(e\) is pivotal for \(B\), and let \(I(B)=\sum_eI_e(B)\). Whether \(e\) is pivotal does not depend on the state of \(e\), so \(I_e(B)\) is twice the probability that \(e\) is pivotal and closed, and also twice the probability that \(e\) is pivotal and open.

\begin{lemma}\label{le:influence}
For \(i=1,2,3\) and every \(\varepsilon>0\) there is \(C\) such that \(I(A_i(R))\le C\,\pi_i(R)\,R^{3/4+\varepsilon}\) for all \(R>n_0\).
\end{lemma}

Let \(m\) be the midpoint of \(e\) and \(s\) its distance from the origin. If \(e\) with \(s\le16n_0\) is pivotal, there are arms from distance \(64n_0\) to \(R\) that do not use \(e\). So these edges contribute at most \(C\pi_i(R)\), and we assume \(s>16n_0\) from now on.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\draw (0,0) rectangle (5.6,5.6);
\node[below right] at (0,5.6) {\small\(\La_R\)};
\draw[fill=black!12] (2.5,2.5) rectangle (3.1,3.1);
\node[below] at (2.8,2.5) {\small\(\La_{n_0}\)};
\draw[black!45] (3.45,3.35) rectangle (4.55,4.45);
\draw[ink,thick] (3.1,2.9) .. controls (3.4,2.9) and (3.5,3.5) .. (3.9,3.85);
\draw[ink,thick] (4.1,3.95) .. controls (4.6,4.1) and (4.7,4.9) .. (5.6,4.8);
\draw[dualc,thick,densely dashed] (4.0,3.9) .. controls (4.5,3.3) and (4.6,1.4) .. (2.9,1.4) .. controls (1.2,1.4) and (1.0,3.4) .. (2.0,4.3) .. controls (2.7,4.9) and (3.6,4.6) .. (4.0,3.9);
\fill (4.0,3.9) circle (1.6pt);
\node at (4.28,3.72) {\small\(e\)};
\node[ink] at (3.12,3.42) {\small\(P\)};
\node[ink] at (4.98,4.98) {\small\(P'\)};
\node at (2.8,-0.45) {\small (a)};
\end{scope}
\begin{scope}[shift={(7.2,0.9)}]
\draw (-0.2,0) -- (7.0,0);
\node[below left] at (7.0,0) {\small\(\partial\La_R\)};
\draw[black!45] (0.4,0) -- (0.4,3.6) -- (6.4,3.6) -- (6.4,0);
\draw[black!45] (2.3,0) -- (2.3,1.3) -- (4.5,1.3) -- (4.5,0);
\draw[black!45] (3.15,0.35) rectangle (3.65,0.85);
\draw[ink,thick] (3.4,0.65) .. controls (3.4,1.6) and (3.0,2.4) .. (3.6,3.6);
\draw[ink,thick] (3.4,0.55) -- (3.4,0);
\draw[dualc,thick,densely dashed] (3.4,0.6) .. controls (2.6,0.75) and (2.0,0.6) .. (1.6,1.4) .. controls (1.3,2.0) and (1.2,2.6) .. (0.4,2.8);
\draw[dualc,thick,densely dashed] (3.4,0.6) .. controls (4.2,0.75) and (4.9,0.6) .. (5.2,1.3) .. controls (5.5,2.0) and (5.6,2.4) .. (6.4,2.7);
\fill (3.4,0.6) circle (1.6pt);
\fill (3.4,0) circle (1.2pt) node[below] {\small\(z\)};
\node[ink] at (3.55,2.1) {\small\(P\)};
\node at (3.85,0.3) {\small\(e\)};
\node at (3.4,-1.35) {\small (b)};
\end{scope}
\end{tikzpicture}
\caption{A closed pivotal edge \(e\) of the one-arm event. Solid: open paths. Dashed: dual-open paths. (a) Far from the boundary there are four arms near \(e\), and one arm near the origin and beyond \(e\). (b) Near the boundary there are four arms up to the distance of \(e\) from \(\partial\La_R\), and then three arms in a half-plane, in the order dual, open, dual.}\label{fig:pivotal}
\end{figure}

\subsection{One arm in the plane}

Let \(e\) be pivotal for \(A_1(R)\) and closed. Let \(K\) be the set of vertices joined to \(\La_{n_0}\) by open paths in \(\La_R\), including the vertices of \(\La_{n_0}\). It does not meet \(\partial\La_R\). One endpoint \(x\) of \(e\) is in \(K\), and the other endpoint \(y\) is joined to \(\partial\La_R\) by an open path \(P'\) outside \(K\). Let \(P\) be an open path from \(x\) to \(\La_{n_0}\). The edges between \(K\) and the infinite component of its complement are closed, and their dual edges form a simple dual-open circuit around \(\La_{n_0}\). It passes through \(e^*\) and lies inside \(\La_R\). See Figure~\ref{fig:pivotal}.

\paragraph{Edges with \(s\le R/2\).} Three events occur in disjoint regions:
\begin{enumerate}
\item[(1)] the arm of \(A_1\) from \(\La_{n_0}\) to distance \(s/4\);
\item[(2)] \(E_4(e,s/4)\). Indeed \(P\) and \(P'\) leave the box of radius \(s/4\) around \(m\), and so do both ends of the circuit at \(e^*\), because the circuit surrounds the origin, which is outside this box;
\item[(3)] the arm of \(A_1\) from distance \(2s\) to \(R\), if \(2s<R\).
\end{enumerate}
By \eqref{eq:qm}, \(I_e\le C\pi_1(R)\alpha_4(s/4)\). At most \(Ck\) edges have \(k\le s<k+1\), so by \eqref{eq:four} these edges contribute at most
\[
 C\pi_1(R)\sum_{k\le R/2}k\cdot k^{-5/4+\varepsilon}\le C\pi_1(R)R^{3/4+\varepsilon}.
\]

\paragraph{Edges with \(s>R/2\).} Let \(b\) be the distance of \(m\) from \(\partial\La_R\). If \(b\ge R/64\), then the arm from \(\La_{n_0}\) to distance \(R/8\) and \(E_4(e,R/128)\) occur in disjoint regions, so \(I_e\le C\pi_1(R)R^{-5/4+\varepsilon}\). There are at most \(CR^2\) such edges.

Let \(b<R/64\), and let \(z\) be a point of \(\partial\La_R\) closest to \(m\). Three events occur in disjoint regions: the arm from \(\La_{n_0}\) to distance \(R/8\), the event \(E_4(e,b/2)\), and
\begin{enumerate}
\item[(3\('\))] three arms in the order dual, open, dual from distance \(2b+2\) to distance \(R/8\) of \(z\), inside \(\La_R\).
\end{enumerate}
To see (3\('\)), consider the strip \(\{v\in\La_R:2b+2\le|v-z|\le R/8\}\). Its two ends are on \(\partial\La_R\). The path \(P\) crosses it, from its inner to its outer side, and cuts it into two topological rectangles, each with one side on \(\partial\La_R\). Since \(K\) does not meet \(\partial\La_R\), neither rectangle contains an open path from \(P\) to \(\partial\La_R\). By planar duality each contains a dual-open path from the inner to the outer side of the strip.

The box \(\La_R\) lies in the half-plane bounded by the side that contains \(z\), also when \(z\) is close to a corner. So by \eqref{eq:three} the event (3\('\)) has probability at most \(C((b+1)/R)^2\). At most \(CR\) edges have \(k\le b<k+1\), and the edges with \(b<R/64\) contribute at most
\[
 C\pi_1(R)\,R\sum_{k\le R/64}(k+1)^{-5/4+\varepsilon}\Bigl(\frac{k+1}R\Bigr)^2\le C\pi_1(R)R^{3/4+\varepsilon}.
\]

\subsection{One open and one dual arm}

Closing an edge can only destroy open arms, and opening it can only destroy dual arms. So an edge \(e\) that is pivotal for \(A_2(R)\) is of one of two kinds.
\begin{itemize}
\item \(A_2(R)\) holds when \(e\) is open and fails when \(e\) is closed. The dual arm is present in both cases. So when \(e\) is closed there is no open path from \(\La_{n_0}\) to \(\partial\La_R\), and \(e\) is pivotal for the open arm. This is the geometry of the previous subsection.
\item \(A_2(R)\) holds when \(e\) is closed and fails when \(e\) is open. This is the same with the two lattices exchanged. The three arms in (3\('\)) now have the order open, dual, open.
\end{itemize}
In both cases the arm of the other kind does not use \(e\). So the regions around \(\La_{n_0}\) and beyond distance \(2s\) are crossed by an open and by a dual-open arm. We may therefore replace \(\pi_1\) by \(\pi_2\) everywhere, using \eqref{eq:qm} for \(i=2\). The sums are the same.

\subsection{One arm in the half-plane}

Let \(e\) be pivotal for \(A_3(R)\) and closed. We define \(K,x,y,P,P'\) as before, now in \(\La_R^+\), where \(P'\) leads from \(y\) to one of the three sides of \(\La_R^+\) other than the bottom side. We call these the outer sides. \(K\) does not meet them, but it does meet the bottom side. Let \(b\) be the distance of \(m\) to the nearest of the four sides and \(z\) a closest point on that side.
\begin{itemize}
\item \emph{Four arms.} The box of radius \(b/2\) around \(m\) lies in \(\La_R^+\). The paths \(P\) and \(P'\) leave it, and since \(e\) is closed they belong to different open clusters. So the dual path that separates these two clusters inside the box passes through \(e^*\) and has both ends on the boundary of the box, and \(E_4(e,b/2)\) occurs.
\item \emph{\(z\) on the bottom side.} If \(P\) and \(P'\) both cross the half-annulus between distances \(2b+2\) and \(\rho\) from \(z\), then there is a dual-open crossing between them, because they belong to different open clusters. So there are three arms in the order open, dual, open.
\item \emph{\(z\) on an outer side.} If the half-annulus between distances \(2b+2\) and \(\rho\) from \(z\) does not reach a corner of \(\La_R^+\), there are three arms in the order dual, open, dual, as in (3\('\)).
\end{itemize}

\paragraph{Edges with \(s\le R/2\).} The height of \(m\) is at most \(s\le R-s\). So \(b\le s\), and we may take \(z\) on the bottom side. With \(\rho=s/4\) both \(P\) and \(P'\) cross the half-annulus in the second item if \(8b+8<s\). The one-arm events from \(n_0\) to \(s/8\) and from \(2s\) to \(R\), the event \(E_4(e,b/2)\) and the three arms from \(2b+2\) to \(s/4\) occur in disjoint regions. If \(8b+8\ge s\) we drop the last event. In both cases
\[
 I_e\le C\pi_3(R)\,(b+1)^{-5/4+\varepsilon}\Bigl(\frac{b+1}s\Bigr)^2 .
\]
For \(k\le s<k+1\) there are at most \(C\) edges with \(j\le b<j+1\) for each \(j<k-1\), and at most \(Ck\) edges with \(b\ge k-1\). These edges contribute at most
\[
 C\pi_3(R)\sum_{k\le R/2}\Bigl[k\cdot k^{-5/4+\varepsilon}+k^{-2}\sum_{j\le k}(j+1)^{3/4+\varepsilon}\Bigr]\le C\pi_3(R)R^{3/4+\varepsilon}.
\]

\paragraph{Edges with \(s>R/2\).} Let \(d\ge b\) be the distance of \(m\) from the nearest corner of \(\La_R^+\), and \(\rho=\min(d/4,R/16)\). The arm from \(n_0\) to \(R/8\) and \(E_4(e,b/2)\) occur, and if \(2b+2<\rho\) also three arms from distance \(2b+2\) to distance \(\rho\) of \(z\). For \(z\) on the bottom side note that \(b\le d/8\) here and that the outer sides are at distance at least \(d-b>\rho\) from \(z\), so that \(P'\) crosses the half-annulus. For \(z\) on an outer side the corners are at distance at least \(d-b>\rho\) from \(z\). For large \(R\) the regions are disjoint. Since \(d\le R\),
\[
 I_e\le C\pi_3(R)\,(b+1)^{-5/4+\varepsilon}\Bigl(\frac{b+1}{d+1}\Bigr)^2 .
\]
There are at most \(C\) edges for given integer parts of \(b\) and \(d\). So these edges contribute at most
\[
 C\pi_3(R)\sum_{k\le R}(k+1)^{-2}\sum_{j\le k}(j+1)^{3/4+\varepsilon}\le C\pi_3(R)R^{3/4+\varepsilon}.
\]
This completes the proof of Lemma~\ref{le:influence}. \qed

\section{Upper bounds for the dimension}\label{sec:upper}

The next lemma is a version of \cite[Theorem~8.1]{SS}.

\begin{lemma}\label{le:upper}
Let \(0<\zeta<\frac34\). Let \(B_R\), \(R\in\N\), be decreasing in \(R\), each depending on finitely many edges, with \(\Prob(B_R)\le R^{-\zeta+o(1)}\) and \(I(B_R)\le R^{3/4-\zeta+o(1)}\). Then almost surely the set of times \(t\) such that \(\omega_t\in B_R\) for all \(R\) has Hausdorff dimension at most \(1-\frac43\zeta\).
\end{lemma}

\begin{proof}
By stationarity it is enough to consider times in \([0,1)\). Let \(S_R=\{t\in[0,1):\omega_t\in B_R\}\), and let \(N_R\) be the number of times in \([0,1)\) at which \(\1\{\omega_t\in B_R\}\) changes. Each edge changes its state at rate \(\frac12\), and this changes the indicator if the edge is pivotal. So \(\E N_R=\frac12I(B_R)\). Divide \([0,1)\) into \(\lceil1/\delta\rceil\) half-open intervals of length at most \(\delta\). If \(S_R\) meets one of them, then \(B_R\) holds at its left end or the indicator changes inside it. So the number \(M_R(\delta)\) of intervals that meet \(S_R\) satisfies
\begin{equation}\label{eq:cover}
 \E M_R(\delta)\le\lceil1/\delta\rceil\,\Prob(B_R)+\tfrac12I(B_R).
\end{equation}
With \(\delta=R^{-3/4}\) the right side is at most \(R^{3/4-\zeta+o(1)}=\delta^{-(1-4\zeta/3)+o(1)}\). So \(\E[\delta^\gamma M_R(\delta)]\to0\) for every \(\gamma>1-\frac43\zeta\), and by Fatou's lemma \(\liminf_{R}\delta^\gamma M_R(\delta)=0\) almost surely. The intervals counted by \(M_R(\delta)\) cover \(\bigcap_RS_R\), and their length tends to \(0\). Hence \(\bigcap_RS_R\) has \(\gamma\)-dimensional Hausdorff measure \(0\).
\end{proof}

By \eqref{eq:exponents}, Lemma~\ref{le:half} and Lemma~\ref{le:influence} the lemma applies to \(B_R=A_i(R)\) with \(\zeta=\zeta_i\). If at time \(t\) there is an infinite cluster as in part \(i\) of Theorem~\ref{th:main}, or a pair of them for \(i=2\), then for all large \(n_0\) it meets the box of radius \(n_0\), and \(\omega_t\in A_i(R)\) for all \(R\). We take the union over the countably many \(n_0\) and obtain the upper bounds \(d_i=1-\frac43\zeta_i\) in Theorem~\ref{th:main}.

\section{Lower bounds for the dimension}\label{sec:lower}

By \eqref{eq:four}, \(r^2\alpha_4(r)=r^{3/4+o(1)}\), and so \(\ell(t)=t^{-4/3+o(1)}\). Lemma~\ref{le:two} and stationarity then give, for every \(\varepsilon>0\), a constant \(C\) with
\begin{equation}\label{eq:corr}
 \frac{\Prob(\omega_s\in A_i(R),\ \omega_t\in A_i(R))}{\pi_i(R)^2}\le C\,|t-s|^{-\frac43\zeta_i-\varepsilon}\qquad(R>n_0,\ s\ne t\in[0,1]).
\end{equation}
Let \(0<\gamma<d_i=1-\frac43\zeta_i\), and choose \(\varepsilon\) with \(\gamma+\frac43\zeta_i+\varepsilon<1\). Let \(S_R=\{t\in[0,1]:\omega_t\in A_i(R)\}\), and let \(\sigma_R\) be the measure on \([0,1]\) with density \(\1\{t\in S_R\}/\pi_i(R)\). Then \(\E\sigma_R([0,1])=1\), and by \eqref{eq:corr} both \(\E\sigma_R([0,1])^2\) and
\[
 \E\iint|t-s|^{-\gamma}\,d\sigma_R(s)\,d\sigma_R(t)
\]
are bounded uniformly in \(R\). As in the proof of \cite[Theorem~6.1]{SS}, there is \(c>0\) such that with probability at least \(c\) we have \(\sigma_R([0,1])>\frac12\) and an energy of at most \(1/c\) for infinitely many \(R\). On this event the closures \(\overline{S_R}\) are decreasing compact sets which carry the measures \(\sigma_R\), and \cite[Lemma~6.2]{SS} shows that \(\bigcap_R\overline{S_R}\) has dimension at least \(\gamma\).

The closures can be removed. On \([0,1]\) the configuration in \(\La_R\) is piecewise constant and right-continuous with finitely many jumps. So a point of \(\overline{S_R}\setminus S_R\) is a jump time. Hence \(\bigcap_R\overline{S_R}\) and \(\bigcap_RS_R\) differ by a countable set, and
\begin{equation}\label{eq:lower}
 \Prob\Bigl(\dim\bigcap_RS_R\ge\gamma\Bigr)\ge c>0 .
\end{equation}
This argument does not need the events to be monotone in the configuration.

If \(t\in\bigcap_RS_R\), then for every \(R\) one of the finitely many vertices of \(\La_{n_0}\) is joined to distance \(R\) by an open path in \(\omega_t\). So one of them is in an infinite open cluster, and for \(i=2\) the same holds for the dual lattice. Therefore, with probability at least \(c\), the times in \([0,1]\) that are considered in part \(i\) of Theorem~\ref{th:main} form a set of dimension at least \(\gamma\). The edges evolve independently and each converges to equilibrium, so the process is mixing in time. Almost surely the same thus happens in \([n,n+1]\) for some \(n\in\N\). With \(\gamma\uparrow d_i\) this proves the lower bounds and completes the proof of Theorem~\ref{th:main}. \qed

\section{Lower bound for the number of pivotal edges}\label{sec:order}

\begin{proof}[Proof of Proposition~\ref{pr:influence}]
The upper bound is Lemma~\ref{le:influence} with \eqref{eq:exponents} and Lemma~\ref{le:half}. Suppose that the lower bound fails. Then there are \(0<\eta<\frac34-\zeta_i\) and a sequence \(R\to\infty\) along which \(I(A_i(R))\le R^{3/4-\zeta_i-\eta}\). Take \(\delta=R^{-3/4+\eta/2}\) in \eqref{eq:cover}. Along the sequence \(\E M_R(\delta)\le R^{3/4-\zeta_i-\eta/2+o(1)}\), and as in the proof of Lemma~\ref{le:upper} the dimension of \(\bigcap_RS_R\) is almost surely at most
\[
 \frac{3/4-\zeta_i-\eta/2}{3/4-\eta/2}<\frac{3/4-\zeta_i}{3/4}=d_i .
\]
This contradicts \eqref{eq:lower} with \(\gamma\) close to \(d_i\).
\end{proof}

\paragraph{Remark.} The proofs use the exponents only through \eqref{eq:exponents}, \eqref{eq:four} and Lemma~\ref{le:half}, so any other proof of these three statements would do as well. For the half-plane there is a sharper statement: the probability of an open arm in \(\Hh\) to distance \(R\) is \(R^{-1/3}\) up to constants, see \cite{IP,Zhou} and Section~\ref{sec:previous}. We have not checked or used it.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}